\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm]{geometry}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Stable single-band inversion of calibrated acoustic and turbulent spectral templates},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\title{Stable single-band inversion of calibrated\\acoustic and turbulent spectral templates}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We consider a fixed empirical acoustic--turbulent spectral family with a shared frequency parameter, an independent turbulence amplitude, and two calibrated foreground components. On any nondegenerate positive frequency band and a fixed compact parameter box, the spectrum has a uniformly stable inverse for a weighted parameter distance that discounts the turbulence scale in proportion to its amplitude. In particular, the inverse remains controlled at the zero-amplitude boundary, where the scale is exactly unidentifiable. A finite sufficiently dense frequency menu retains this comparison. Under deterministic absolute error \(\delta\) and a turbulence amplitude bounded below by \(b>0\), the minimax absolute scale error is of order \(\min(H,\delta/b)\), where \(H\) is the scale interval width. The proof separates fractional Taylor germs and complex acoustic singularities, then controls true normalized secants including distinct limiting scales. These conclusions concern the exact stipulated templates, not detector forecasts or nonlinear fluid dynamics.
\end{abstract}

\section{Introduction and model}
Empirical spectra for gravitational waves from cosmological phase transitions often include acoustic and turbulent contributions with different frequency dependences \cite{caprini16,caprini20}. A finite lifetime of the acoustic source can reduce its gravitational-wave contribution \cite{guo21}. This reduction does not, by itself, impose a quantitative identity between missing gravitational-wave production and turbulent fluid kinetic energy. We therefore allow the two spectral amplitudes to vary independently.

Reconstruction studies use combined signal features, foreground models, and instrument response to constrain phase-transition parameters \cite{caprini24,boileau23}. A separate question is whether even the exact stipulated spectral templates, with uncertain foreground parameters, permit a globally stable inverse on just one positive band. This question is particularly subtle when a component becomes weak: its amplitude may remain identifiable while its scale becomes invisible. Local Jacobian rank away from zero amplitude cannot settle uniform stability near that boundary.

We freeze a calibrated mathematical observation model. Let \(I=[f_0,f_1]\) with \(0<f_0<f_1<\infty\), set \(r=27/19\), and define
\begin{align}
 S_p(f)&=(f/p)^3\left(\frac{7}{4+3(f/p)^2}\right)^{7/2},&
 K_p(f)&=(f/(rp))^3(1+f/(rp))^{-11/3},\label{eq:shapes}\\
 T_{p,h}(f)&=K_p(f)\frac{h}{f+h},&
 E_c(f)&=\exp(-f^2/c^2). \label{eq:shapes2}
\end{align}
The output for \(\theta=(A,p,B,h,C,D,c)\) is
\begin{equation}
Y_\theta(f)=A S_p(f)+B T_{p,h}(f)+f^{2/3}(C+D E_c(f)).
\label{eq:model}
\end{equation}
Here \(p\) is the acoustic frequency parameter, the nominal turbulent frequency is \(rp\), and \(h\) denotes the Hubble damping frequency divided by \(8\pi\) in the empirical formula. We need not identify the nominal turbulent frequency with the maximum of its full damped spectrum. The two foreground shapes are stipulated; they need not reproduce actual astrophysical populations. Reference-frequency factors are absorbed in \(C,D\).

The coordinates vary independently over a product of compact intervals. The intervals for \(A,p,C,D,c\) lie strictly inside \((0,\infty)\), and
\begin{equation}
0<h_-<h_+<r p_{\min},\qquad h\in[h_-,h_+],\quad H=h_+-h_-,
\quad 0\le B\le B_{\max},
\label{eq:prior}
\end{equation}
where \(B_{\max}>0\). All bounds and the band are fixed. Observations are absolute calibrated spectral values, not normalized measurements or statistical power-spectrum estimates. No unknown detector response is included.

\section{Main result}
For pairs of parameter vectors define their weighted separation by
\begin{equation}
 d(\theta,\theta')=|A-A'|+|p-p'|+|B-B'|+\min(B,B')|h-h'|
 +|C-C'|+|D-D'|+|c-c'|.
\label{eq:d}
\end{equation}
It is zero precisely when all coordinates agree except for the irrelevant scale if \(B=B'=0\).

\begin{theorem}[Uniform inverse]\label{thm:main}
There exist \(0<m\le M<\infty\), dependent only on the fixed box and band, such that every pair in the box satisfies
\begin{equation}
 m\,d(\theta,\theta')\le\norm{Y_\theta-Y_{\theta'}}_{C(I)}
 \le M\,d(\theta,\theta').
\label{eq:main}
\end{equation}
There is also a finite predetermined set of distinct tags in \(I\) for which the same conclusion holds with the uniform norm replaced by the maximum absolute tag difference, with possibly different constants.
\end{theorem}

\begin{theorem}[Weak-component scale risk]\label{thm:risk}
Write \(R_h(\delta;b)\) for the minimax worst absolute error of the scale from a record \(y\) satisfying \(\norm{y-Y_\theta}_{C(I)}\le\delta\), over the restricted prior \(B\ge b>0\). Then for every \(0<b\le B_{\max}\) and \(\delta\ge0\),
\begin{equation}
 R_h(\delta;b)\asymp \min(H,\delta/b),
\label{eq:risk}
\end{equation}
with constants depending only on the fixed box and band. The same holds for the finite tag menu of Theorem~\ref{thm:main} under arbitrary bounded deterministic errors at the tags. In the unrestricted prior including \(B=0\), the scale risk is exactly \(H/2\) even for exact records.
\end{theorem}

The notation \(\asymp\) means two-sided inequalities with fixed positive numerical factors. The constants are existential; they are not asserted to be practically favorable or uniform if the band or the prior margins degenerate. The quantity \(d\) need not be a literal metric in arbitrary numerical units. Section~\ref{sec:metric} explains its equivalent quotient metric.

\section{Analytic separation}
\subsection{Fractional-origin germs}
All templates are real analytic for \(f>0\). Hence equality on \(I\) implies equality throughout \((0,\infty)\). The acoustic and turbulent terms, including their parameter differences and derivatives, extend holomorphically to a neighborhood of zero. Their local branches are fixed by the positive real powers.

Suppose \(F(f)+f^{2/3}G(f)=0\) on the positive axis with \(F,G\) holomorphic germs at zero. Substituting \(f=u^3\) gives \(F(u^3)+u^2G(u^3)=0\). The Taylor degrees of the first summand are \(0\) modulo three; those of the second are \(2\) modulo three. Thus both germs vanish. This separates the foreground from the other terms in exact identities. It uses no observations at zero, complex frequencies, or analytically continued noisy data.

For exact equality of foregrounds put \(t=f^2\). The entire functions \(C+D e^{-t/c^2}\) and \(C'+D'e^{-t/c'^2}\) agree. Their first two derivatives at zero identify \(D/c^2\) and \(D/c^4\). Since \(D,D'>0\), this determines \(c,D\), and the value at zero determines \(C\). We will also use the following infinitesimal version:
\begin{equation}
 \gamma+e e^{-t/c^2}+(2D/c^3)j\,t e^{-t/c^2}=0
 \quad\Longrightarrow\quad \gamma=e=j=0.
\label{eq:fg}
\end{equation}
Indeed, multiplication by \(e^{t/c^2}\), followed by two derivatives in \(t\), gives \(\gamma=0\). The remaining polynomial gives \(e=j=0\). Both versions use the stipulated positive lower bound for \(D\).

\subsection{Complex acoustic singularities}
The acoustic function has continuation
\begin{equation}
 S_p(z)=7^{7/2}p^4 z^3(4p^2+3z^2)^{-7/2},\qquad
 \partial_p S_p(z)=S_p(z)\left(\frac4p-\frac{28p}{4p^2+3z^2}\right).
\label{eq:sbranch}
\end{equation}
At \(z_s=2ip/\sqrt3\), the denominator inside the power has a simple zero and the numerator is nonzero. The acoustic term therefore has order \((z-z_s)^{-7/2}\), and its actual frequency derivative has the stronger order \((z-z_s)^{-9/2}\), with nonzero leading coefficients.

More precisely, each function can initially be defined holomorphically in the right half-plane by the branch consistent with positive real values. The identity theorem extends separated identities to this half-plane. As \(z_s\) is approached horizontally from the right, a factor whose denominator does not vanish at \(z_s\) has a compatible local holomorphic branch and is bounded. For distinct \(p,p'>0\), the acoustic branch points differ. All turbulent terms and their relevant derivatives and differences are bounded near either acoustic branch point: the turbulent singularities are on the negative real axis. In particular the shared frequency derivative is
\begin{equation}
 \partial_p T_{p,h}(z)=T_{p,h}(z)
 \left(-\frac3p+\frac{11z}{3p(rp+z)}\right).
\label{eq:sharedp}
\end{equation}
It has no singularity at \(z_s\). Multiplication by the appropriate local power, with the branch fixed on the approach, isolates each leading acoustic coefficient.

\subsection{Exact scale divided differences}
For allowed scales \(h,k\) define
\begin{equation}
 Q_{p,h,k}(z)=K_p(z)\frac{z}{(z+h)(z+k)}.
\label{eq:Q}
\end{equation}
This is the exact divided difference \((T_{p,h}-T_{p,k})/(h-k)\) at distinct scales, and equals \(\partial_h T_{p,h}\) at coincidence. It depends continuously on all parameters on \(I\) in the \(C^1\) norm. The separation condition in \eqref{eq:prior} also ensures that \(K_p\) is analytic and nonzero at \(-h,-k\). Consequently \(Q\) has a nonzero pole at \(-k\) distinct from that of \(T_{p,h}\) when \(h\ne k\), and a nonzero double pole at \(-h\) when \(h=k\).

We can avoid negative-frequency continuation entirely for the independence needed below. At any two fixed positive points \(z_1<z_2\), divide both sample rows by \(K_p(z_i)>0\). Then
\begin{align}
&\det
 \begin{pmatrix}
 T_{p,h}(z_1)/K_p(z_1)& Q_{p,h,k}(z_1)/K_p(z_1)\\
 T_{p,h}(z_2)/K_p(z_2)& Q_{p,h,k}(z_2)/K_p(z_2)
 \end{pmatrix}\notag\\
&\hspace{10mm}=\frac{hk(z_2-z_1)}
 {(z_1+h)(z_2+h)(z_1+k)(z_2+k)}>0.
\label{eq:det}
\end{align}
Therefore \(T_{p,h}\) and \(Q_{p,h,k}\) are linearly independent for all allowed pairs, including coincidence. This is a residual two-column statement, not a two-tag recovery theorem for the full model.

\section{Global identification and the true differential}
\begin{lemma}[Exact identification]\label{lem:inject}
Equality \(Y_\theta=Y_{\theta'}\) on \(I\) is equivalent to \(d(\theta,\theta')=0\).
\end{lemma}
\begin{proof}
The fractional-origin argument separates the foreground, so its three parameters agree. In the remaining equality, if \(p\ne p'\), approach the acoustic branch point of \(S_p\). By \eqref{eq:sbranch}, only this term has the singular order \(-7/2\), with nonzero amplitude \(A\). This contradicts equality. Thus \(p=p'\), and the same divergence forces \(A=A'\).

The remaining equality is \(B T_{p,h}=B'T_{p,h'}\). On the positive band divide by \(K_p\) and clear denominators:
\[
 B h(f+h')=B'h'(f+h).
\]
Comparing linear and constant coefficients proves \(B=B'\), and if this amplitude is positive then \(h=h'\). If it vanishes both scales are invisible. Conversely the stated parameter equivalence plainly gives equal records.
\end{proof}

The full differential at a parameter \(\theta\), applied to an increment \((a,q,\beta,\eta,\gamma,e,j)\) in the displayed order of coordinates, is
\begin{align}
 DY_\theta={}&aS_p+q(A\partial_p S_p+B\partial_p T_{p,h})
       +\beta T_{p,h}+B\eta Q_{p,h,h}\notag\\
 &+f^{2/3}\bigl[\gamma+eE_c+(2D/c^3)j f^2 E_c\bigr].
\label{eq:diff}
\end{align}
In a vanishing differential, the fractional-origin decomposition and \eqref{eq:fg} give \(\gamma=e=j=0\). The leading order \(-9/2\) in \eqref{eq:sbranch} forces \(q=0\), since \(A>0\) and \eqref{eq:sharedp} is bounded at the branch point. Order \(-7/2\) then gives \(a=0\). Equation \eqref{eq:det} gives \(\beta=B\eta=0\). Thus the differential is injective whenever \(B>0\), while its only null direction at \(B=0\) is that of the absent scale. The differential alone, however, leaves open the uniform comparison when the two scales in a secant do not coalesce as their amplitudes vanish.

\section{Uniform secant estimates}
We now prove the continuum part of Theorem~\ref{thm:main}. After exchanging the two parameters if necessary, take \(B\ge B'\). Use the notation \(\Delta x=x-x'\). The exact difference is
\begin{align}
Y_\theta-Y_{\theta'}={}&\Delta A\, S_p+A'(S_p-S_{p'})
 +\Delta B\,T_{p,h} \notag\\
 &+B'(T_{p,h}-T_{p',h})
 +B'\Delta h\,Q_{p',h,h'}\notag\\
 &+f^{2/3}\left[\Delta C+\Delta D\,E_c+D'(E_c-E_{c'})\right].
\label{eq:secant}
\end{align}
Each single-parameter difference aside from the already exact \(h\) quotient is the coordinate difference times an integrated derivative. All such derivatives and the \(Q\) family are bounded uniformly on the compact parameter box in \(C^1(I)\), where the norm is the sum of the function and first frequency derivative sup norms. Fixed bounded amplitudes therefore give a finite \(L>0\) such that
\begin{equation}
 \norm{Y_\theta-Y_{\theta'}}_{C^1(I)}\le L d(\theta,\theta').
\label{eq:C1}
\end{equation}
In particular this proves the upper estimate, including large scale changes at small amplitudes.

For the lower estimate suppose no \(m>0\) exists. There are sequences \(\theta_n,\theta_n'\) with \(d_n=d(\theta_n,\theta_n')>0\) and \(\norm{Y_{\theta_n}-Y_{\theta_n'}}_{C(I)}/d_n\to0\). Order their amplitudes \(B_n\ge B_n'\). Both vectors have convergent subsequences by compactness. Since \(d_n\) is bounded, their limiting spectra are equal. Lemma~\ref{lem:inject} implies that their limiting coordinates agree except possibly the scale when the common limiting amplitude is zero. In either case \(d_n\to0\). Denote the common limits of the other coordinates by \(A_0,p_0,B_0,C_0,D_0,c_0\) and the scale limits by \(h_0,h_1\).

Consider the normalized coefficient vector
\[
 \frac{1}{d_n}\bigl(\Delta A_n,\Delta p_n,\Delta B_n,
 B_n'\Delta h_n,\Delta C_n,\Delta D_n,\Delta c_n\bigr).
\]
It has exactly unit \(\ell^1\) norm, so a subsequence converges to \((a,q,\beta,\eta,\gamma,e,j)\) of norm one. Divide \eqref{eq:secant} by \(d_n\). Smoothness on the compact box ensures convergence of each integrated derivative in \(C^1(I)\). In the term depending on \(p-p'\) at fixed \(h_n\), the derivative is evaluated in the limit at \(h_0\), with prefactor \(B_0\). The exact \(h\) quotient, crucially, converges to \(Q_{p_0,h_0,h_1}\) whether or not the two scales coalesce. Hence the normalized spectral difference converges uniformly to
\begin{align}
 &aS_{p_0}+q(A_0\partial_p S_{p_0}+B_0\partial_p T_{p_0,h_0})
 +\beta T_{p_0,h_0}+\eta Q_{p_0,h_0,h_1}\notag\\
 &\hspace{8mm}+f^{2/3}\bigl[\gamma+eE_{c_0}+(2D_0/c_0^3)j f^2 E_{c_0}\bigr].
\label{eq:lim}
\end{align}
This limit is zero by the hypothesis. The fractional-origin separation again kills \(\gamma,e,j\); the stronger acoustic singularity kills \(q\), and the remaining acoustic singularity kills \(a\). Finally \eqref{eq:det} kills \(\beta,\eta\), with no coincidence assumption on \(h_0,h_1\). This contradicts unit norm. Therefore a fixed \(m>0\) exists.

The proof controls secants over the entire parameter box, not merely infinitesimal directions at \(B>0\). In particular \eqref{eq:lim} uses an exact two-scale quotient when \(B_n,B_n'\to0\) and \(h_0\ne h_1\); replacing it by a differential at an arbitrary intermediate scale would not be justified.

\subsection{Finite predetermined sampling}
Take a finite distinct tag set \(Z\subset I\) with covering radius
\[
 \rho_Z=\max_{f\in I}\min_{z\in Z}|f-z|\le m/(2L).
\]
A sufficiently fine fixed grid including both endpoints has this property. For a difference \(g=Y_\theta-Y_{\theta'}\), choose a maximum point of \(|g|\). By \eqref{eq:C1} and the mean value estimate,
\[
 \max_{z\in Z}|g(z)|\ge \norm{g}_{C(I)}-L d\,\rho_Z\ge (m/2)d.
\]
The upper estimate is inherited directly from the continuum. This completes Theorem~\ref{thm:main}. Neither a minimal tag count nor an explicit grid size is asserted.

\section{Scale minimax error and a quotient metric}
To prove Theorem~\ref{thm:risk}, minimize the record discrepancy over the restricted compact prior \(B\ge b\). A minimizer exists by continuity of the spectral map in the uniform norm, also for bounded observed functions. Its discrepancy is at most \(\delta\), since the truth is feasible. The exact spectra of the fitted and true parameters thus differ by at most \(2\delta\). By \eqref{eq:main},
\[
 |\widehat h-h|\le \min(H,2\delta/(mb)).
\]
The same estimate with \(m/2\) holds for the predetermined finite menu.

For a lower bound, fix all other coordinates and take \(B=B'=b\). Write \(K=\sup_{\theta}\norm{\partial_h T_{p,h}}_{C(I)}>0\), finite by the compact margins. Choose two scales separated by \(s=\min(H,2\delta/(Kb))\), which is possible throughout the interval. Their exact records differ by at most \(bKs\le2\delta\). The same arithmetic midpoint record is therefore admissible for both states under error \(\delta\). Every estimator at that record has worst absolute error at least \(s/2\). This also holds for randomized estimates under maximum expected absolute error by averaging the triangle inequality. The same midpoint obstruction works at the tags. For \(\delta=0\) the restricted risk is zero by injectivity. Both bounds are uniform in \(b,\delta\), proving \eqref{eq:risk}. When \(B=0\), two endpoint scales have identical full records, forcing worst error at least \(H/2\); the midpoint estimator attains it throughout the prior.

\subsection{Metric precision}\label{sec:metric}
The raw formula \eqref{eq:d} can violate the triangle inequality in numerical units with \(H>2\): endpoints with equal positive \(B\) and scale distance \(H\) have direct cost \(BH\), but passing through \(B=0\) costs \(2B\). Define \(\rho(h,h')=|h-h'|/\max(1,H/2)\), of diameter at most two. The amplitude--scale term
\[
 \widetilde d((B,h),(B',h'))=|B-B'|+\min(B,B')\rho(h,h')
\]
is a metric on the quotient identifying all zero-amplitude scales. To see the triangle inequality, let \(u=\min(B,B')\) and \(J\) be an intermediate amplitude. If \(J\ge u\), every angular coefficient on the two legs is at least \(u\), so the claim follows from both ordinary triangle inequalities. If \(J<u\), the radial excess in those legs is \(2(u-J)\), while their angular sum is at least \(J\rho(h,h')\). The excess absorbs \((u-J)\rho(h,h')\) because the angular diameter is at most two. The other metric axioms are immediate on the quotient.

Adding the remaining absolute coordinate differences gives a genuine quotient metric equivalent to \(d\) with fixed factors \(1\) and \(\max(1,H/2)\). Thus uniform bi-Lipschitz inversion is literal for this metric, while inequality \eqref{eq:main} holds unchanged for the original separation.

\section{Scope}
The result isolates a single-band observability property of the precise calibrated family \eqref{eq:model}. The acoustic and turbulence templates in \cite{caprini16,caprini20} motivate the functional shapes, and the finite-lifetime suppression in \cite{guo21} concerns gravitational-wave production rather than an identity fixing the independent turbulent amplitude. Combined-signal reconstruction in \cite{caprini24} uses double-broken-power-law features and a statistical inference pipeline. The foreground model in \cite{boileau23} includes a broken-power-law galactic component and instrumental noise, unlike our prescribed Gaussian cutoff and deterministic absolute error.

The theorem does not establish actual gravitational-wave detectability or physical microparameter recovery, justify these templates as exact spectra outside this model, or prove a nonlinear sound-to-turbulence cascade. It uses a fixed frequency ratio, positive nuisance margins, a compact scale range, known calibration and a nondegenerate band. The constants can be poor on a finite experimental band. No detector or multiband optimality conclusion follows.

\paragraph{Use of AI and contact.} ChatGPT extensively assisted mathematical research, proof development, drafting and checking under the author's direction. \texttt{lintao\_mailbox@163.com}; ORCID 0009-0004-1291-515X.

\end{document}